\documentclass[11pt]{article}

\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.00in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{cite}
\usepackage{authblk}

\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	filecolor=blue,
	urlcolor=blue,
	citecolor=cyan,
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks
\numberwithin{equation}{section}
\begin{document}

\title{Judicious partitions of hypergraphs and weighted hypergraphs}

\author[1]{Qi Wu\footnote{Email: wuqimath@163.com.}}

\author[2]{Jiabao Yang\footnote{Email: jbyang1215@163.com. }}

\date{}

\affil[1]{\small School of Mathematics and Statistics, Jiangsu Normal University, Xuzhou, Jiangsu 221116, China}
\affil[2]{\small School of Mathematics, Nanjing University, Nanjing, Jiangsu, 210093, China }

\maketitle

\begin{abstract}
For each integer $k\ge2$, let $C_k^*$ be the smallest constant such that every hypergraph with $m_1$ edges of size $1$, $m_2$ edges of size $2$ and no other edges admits a partition into $k$ classes, each containing at most $m_1/k+m_2/\binom{k+1}{2}+C_k^*$ edges.
Bollob\'as and Scott conjectured that such a constant exists, and Ma, Yen and Yu proved their conjecture.
In this paper, we prove that $C_k^*=(k-1)/k$.
More generally, suppose that the edges have nonnegative weights.
Let $w_i$ denote the total weight of the edges of size $i$ and let $\Delta_1$ be the maximum weight of an edge of size $1$, or zero if there is no such edge.
We show that there is a partition into $k$ classes such that the edges contained in each class have total weight at most $(w_1+(k-1)\Delta_1)/k+w_2/\binom{k+1}{2}$.
We also extend this bound to hypergraphs with edges of arbitrary sizes and characterize extremal graphs.
For $k\ge3$, the resulting bound improves that of Lin and Zeng whenever some edge of size at least $2$ has positive weight.
\end{abstract}
\noindent\textbf{Keywords.} Judicious partition, Max $k$-Cut, weighted hypergraphs, extremal graphs.

\section{Introduction}

Let $G$ be a graph with $m$ edges and let $k\ge2$ be an integer.
For $X\subseteq V(G)$, let $e(X)$ denote the number of edges of $G$ contained in $X$.
Given a partition $V_1,\ldots,V_k$ of $V(G)$, the number of edges joining distinct classes is $m-\sum_{i=1}^k e(V_i)$.
The Max $k$-Cut problem asks for a partition maximizing this number or, equivalently, minimizing $\sum_{i=1}^k e(V_i)$.
For $k=2$, this is the classical Max-Cut problem.

A partition minimizing this sum need not minimize its largest summand.
For example, consider the disjoint union of two copies of $K_{k+1}$.
In any maximum $k$-cut, exactly one edge of each copy lies within a class.
By permuting the classes in one copy, we may arrange for the two edges to lie in the same class or in different classes.
It is therefore natural to ask how small $\max_{1\le i\le k}e(V_i)$ can be.
Bollob\'as and Scott \cite{BS02} called problems in which several quantities are optimized simultaneously \emph{judicious partitioning problems}.
For surveys of these problems, we refer the reader to Scott \cite{Scott} and Wu and Hou \cite{WH}.

Bollob\'as and Scott \cite{BS93} proved that for each integer $k\ge2$, every graph with $m$ edges admits a partition into $k$ classes, each containing at most $m/\binom{k+1}{2}$ edges.
The complete graph $K_{k+1}$ shows that this bound is sharp, since some class must contain at least two vertices.
For large $m$, Bollob\'as and Scott \cite{BS99} improved this bound to
\[
\frac{m}{k^2}+\frac{k-1}{2k^2}
\left(\sqrt{2m+\frac14}-\frac12\right)
\]
edges per class, with equality for $K_{kn+1}$ for every positive integer $n$.

As Bollob\'as and Scott \cite{BS02} observed, even in a uniform hypergraph, deleting the vertices already assigned to classes may leave edges of different sizes.
For example, if we first assign a vertex $v$ of a graph to a class, then deleting $v$ from each edge replaces every edge $\{u,v\}$ by $\{u\}$ and leaves all other edges unchanged.
This leads naturally to the study of judicious partitions of hypergraphs with edges of size at most $2$.

Let $G=(V,E)$ be a hypergraph, where $V$ is a finite set and $E$ is a family of $m$ distinct nonempty subsets of $V$.
For a set $X$, let $\binom{X}{2}$ denote the family of all subsets of $X$ of size $2$.
For $i\ge1$, let $E_i$ be the family of edges of size $i$ and let $m_i=|E_i|$.
A partition of $G$ into $k$ classes is a partition $V_1,\ldots,V_k$ of $V$, where empty classes are allowed.
If $|V|\ge k$, we may always split classes to avoid empty ones without increasing the maximum number of edges in a class.
For $X\subseteq V$, let $\mu(X)$ denote the number of edges of $G$ contained in $X$.

We first consider the case $m=m_1+m_2$.
If each vertex is assigned independently and uniformly at random to one of the $k$ classes, then $\mathbb E\mu(V_i)=m_1/k+m_2/k^2$ for each $i$.
The difficulty is to bound all $k$ quantities simultaneously.
Bollob\'as and Scott \cite{BS02} proposed the following extension of their bound $m/\binom{k+1}{2}$ for graphs.

\begin{conjecture}[Bollob\'as and Scott \cite{BS02}]\label{conj:constant}
For each fixed integer $k\ge2$, every hypergraph with $m=m_1+m_2$ edges, of which $m_i$ have size $i$ for $i=1,2$, admits a partition into $k$ classes, each containing at most
\begin{equation}\label{eq:conj}
\frac{m_1}{k}+\frac{m_2}{\binom{k+1}{2}}+O(1)
\end{equation}
edges.
\end{conjecture}

Ma, Yen and Yu \cite{MYY} proved Conjecture~\ref{conj:constant}.
In fact, their proof yields the stronger asymptotic bound $m_1/k+m_2/k^2+O(m_2^{4/5})$ as $m_2\to\infty$ (see \cite{Ma,HZ}).
Bollob\'as and Scott \cite{BS02} also conjectured that, for fixed $k\ge2$, every such hypergraph admits a partition into $k$ classes, each containing at most $m_1/k+m_2/k^2+O(\sqrt{m})$ edges.
Hou and Zeng \cite{HZ} confirmed this conjecture.
More precisely, they proved that there is a partition in which each class contains at most
\[
\frac{m_1}{k}+\frac{m_2}{k^2}
+\frac{k-1}{2k^2}\sqrt{2(km_1+m_2)}+O(1)
\]
edges.
This bound is sharp up to the $O(1)$ term, as shown by the complete graphs $K_{kn+1}$.
Hou and Zeng further conjectured that the bound can be replaced by
\[
\frac{m_1}{k}+\frac{m_2}{k^2}
+\frac{k-1}{2k^2}
\left(\sqrt{2(km_1+m_2)+(k-1/2)^2}+k-1/2\right),
\]
and verified this conjecture for $k=2$.

Thus, when the coefficient of $m_2$ is $1/k^2$, an error term of order $\sqrt{m}$ is unavoidable in general.
On the other hand, Ma, Yen and Yu \cite{MYY} showed that increasing this coefficient to $1/\binom{k+1}{2}$ allows the error term to depend only on $k$.
It is therefore natural to ask for the best possible constant in \eqref{eq:conj}.

\begin{problem}\label{prob:best}
For each integer $k\ge2$, determine the least constant $C_k^*$ such that every hypergraph $G$ with $m_i$ edges of size $i$, $i=1,2$, and no other edges admits a partition into $k$ classes, each containing at most
\[
\frac{m_1}{k}+\frac{m_2}{\binom{k+1}{2}}+C_k^*
\]
edges.
\end{problem}

To obtain a lower bound on $C_k^*$, consider the hypergraph consisting of all edges of size $1$ or $2$ on $k+1$ vertices.
In any partition into $k$ classes, some class contains at least two vertices and hence at least three edges.
Since $m_1=k+1$ and $m_2=\binom{k+1}{2}$, it follows that
\[
C_k^*\ge 3-\frac{k+1}{k}-1=\frac{k-1}{k}.
\]
In this paper, we show that $C_k^*=(k-1)/k$ for every $k\ge2$.
In fact, this follows from a more general result on weighted hypergraphs.

Let $G=(V,E)$ be a hypergraph with a weight function $w\colon E\to\mathbb{R}_{\ge0}$.
For $i\ge1$, let $w_i$ denote the total weight of the edges of size $i$ and let $\Delta_1$ denote the maximum weight of an edge of size $1$, where $\Delta_1=0$ if $E_1=\emptyset$.
We adopt the convention that $w(F)=0$ whenever $F\subseteq V$ and $F\notin E$, and write $w(v)=w(\{v\})$ for $v\in V$.
Repeated copies of an edge may be replaced by a single edge whose weight is the sum of their weights.
The unweighted case corresponds to assigning weight $1$ to every edge.

An edge $F$ \emph{meets} a set $X\subseteq V$ if $F\cap X\ne\emptyset$.
Let $\mu(X)$ and $d(X)$ denote the total weights of the edges contained in $X$ and the edges meeting $X$, respectively.
Thus
\[
\mu(X)=\sum_{\substack{F\in E\\F\subseteq X}}w(F)
\quad\text{and}\quad
d(X)=\sum_{\substack{F\in E\\F\cap X\ne\emptyset}}w(F).
\]
For each integer $k\ge2$, let
\[
g_k(G)=\min_{V_1,\ldots,V_k}\max_{1\le i\le k}\mu(V_i),
\]
where the minimum is taken over all partitions $V_1,\ldots,V_k$ of $V$.

For graphs with nonnegative edge weights, Gutin, Nielsen, Yeo and Zhou \cite{GNYZ} proved that
\[
g_k(G)\le \frac{w_2}{k^2}+\frac{k-1}{2k^2}\max_{v\in V}d(\{v\}).
\]
Their bound is best possible for every integer $k\ge2$.

For weighted hypergraphs with edges of size at most $2$, Bollob\'as and Scott \cite{BS02} asked whether there is a bipartition in which each class meets edges of total weight at least $(w_1-\Delta_1)/2+2w_2/3$.
Since $d(X)=w_1+w_2-\mu(V\setminus X)$ for every $X\subseteq V$, their question is equivalent to asking whether $g_2(G)\le (w_1+\Delta_1)/2+w_2/3$.
In the unweighted case, Haslegrave \cite{Has} proved that $g_2(G)\le (m_1+1)/2+m_2/3$, even if edges of size $2$ are allowed to occur more than once.
Together with the example following Problem~\ref{prob:best}, this shows that $C_2^*=1/2$.

In the weighted case, Xu, Yan and Zhang \cite{XYZ} obtained a weaker bound than that proposed by Bollob\'as and Scott.
When the weights are positive integers, Zeng and Hou \cite{ZH} proved that $G$ admits a bipartition in which each class meets edges of total weight at least $(m_1-1)/6+(w_1-\Delta_1)/3+2w_2/3$.
Lin and Zeng \cite{LZ} subsequently answered the question of Bollob\'as and Scott in the affirmative by proving the following more general result.

\begin{theorem}[Lin and Zeng {\cite{LZ}}]\label{thm:LZ}
Let $k\ge2$ be an integer and let $G$ be a hypergraph with nonnegative edge weights.
Then $G$ admits a partition $V_1,\ldots,V_k$ such that
\[
\mu(V_i)\le\frac{w_1+(k-1)\Delta_1}{k}
+\sum_{j\ge2}\frac{w_j}{j(k-1)+1}
\quad \text{for every } 1\le i\le k.
\]
\end{theorem}

When all edges have size at most $2$, it follows from Theorem~\ref{thm:LZ} that $g_k(G)\le (w_1+(k-1)\Delta_1)/k+w_2/(2k-1)$.
For $k=2$, this is precisely the bound proposed by Bollob\'as and Scott.
For $k\ge3$, however, the coefficient $1/(2k-1)$ of $w_2$ is larger than the coefficient $1/\binom{k+1}{2}$ of $m_2$ in \eqref{eq:conj}.

In the following theorem, we replace $1/(2k-1)$ by $1/\binom{k+1}{2}$ without changing the contribution of the edges of size $1$.
The complete graph $K_{k+1}$ with all edge weights equal to $1$ shows that this coefficient is best possible.
We also characterize all cases of equality, including those for $k=2$.
Here and below, the characterization is understood after deleting all edges of weight zero and then all isolated vertices.

\begin{theorem}\label{thm:pairs}
Let $k\ge2$ be an integer and let $G$ be a hypergraph with nonnegative edge weights and edges of size at most $2$.
Then
\begin{equation}\label{eq:pairs}
g_k(G)\le\frac{w_1+(k-1)\Delta_1}{k}+\frac{w_2}{\binom{k+1}{2}}.
\end{equation}
If all edge weights are zero, then equality holds.
Otherwise, equality holds if and only if one of the following conditions is satisfied.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt]
\item $|V|=k+1$ and $E_2=\binom{V}{2}$.
All edges of size $2$ have the same positive weight, and $w(v)$ is constant on $V$, possibly zero.
\item Every edge has size $1$, all edges have the same positive weight and $|E_1|\equiv1\pmod k$.
\end{enumerate}
\end{theorem}

In the unweighted case, $\Delta_1\le1$, with equality if and only if $m_1>0$.
Thus the following corollary of Theorem~\ref{thm:pairs} settles Problem~\ref{prob:best}.

\begin{corollary}\label{cor:best}
Let $k\ge2$ be an integer and let $G$ be a hypergraph with $m=m_1+m_2$ edges, of which $m_i$ have size $i$ for $i=1,2$.
Then
\[
g_k(G)\le\frac{m_1}{k}+\frac{m_2}{\binom{k+1}{2}}+\frac{k-1}{k}.
\]
Moreover, equality holds if and only if one of the following conditions is satisfied.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt]
\item Apart from isolated vertices, $G$ consists of all edges of size $1$ or $2$ on $k+1$ vertices.
\item $m_2=0$ and $m_1\equiv1\pmod k$.
\end{enumerate}
In particular, $C_k^*=(k-1)/k$.
\end{corollary}

We next consider hypergraphs with edges of arbitrary sizes.
For $k=2$, Bollob\'as and Scott \cite{BS00,BS02} proved that every hypergraph $G$ admits a bipartition in which each class meets at least $(m_1-1)/3+\sum_{j\ge2}jm_j/(j+1)$ edges.
Equivalently, $g_2(G)\le (2m_1+1)/3+\sum_{j\ge2}m_j/(j+1)$.

For a random partition as above, the expected number of edges contained in each class is $\sum_{j\ge1}m_j/k^j$.
For hypergraphs with bounded edge sizes, several results relate $g_k(G)$ to this expectation.
When $m=m_1+m_2+m_3$, Zhang, Tang and Yan \cite{TYZ} proved that $g_2(G)\le m_1/2+m_2/4+4m_3/27+o(m)$.
Under the same assumption, it follows from a result of Lin and Zeng \cite{LZ} that $g_k(G)\le m_1/k+m_2/k^2+m_3/k^3+O(m^{6/7})$ for every fixed integer $k\ge2$.
For fixed $R\ge2$, Hu and Xu \cite{HuXu} proved that if $m=\sum_{j=1}^R m_j$ and the maximum degree of $G$ is $o(m)$, then $g_2(G)\le\sum_{j=1}^R m_j/2^j+o(m)$.

A hypergraph is called $r$-uniform if every edge has size $r$.
In this case, the above expectation is $m/k^r$.
For $3$-uniform hypergraphs with $m$ edges, Bollob\'as and Scott \cite{BS97} proved that $g_k(G)\le m/k^3+O(m^{6/7})$.
Lin and Zeng \cite{LZ3} improved the error term to $O(m^{2/3})$.
For $k=2$, Yang and Zeng \cite{YZ} further showed that $g_2(G)\le m/8-(\sqrt[3]{6}/16-o(1))m^{1/3}$.
For fixed integers $r\ge4$ and $k\ge2$, Hou, Wu and Yan \cite{HWY} proved that every $r$-uniform hypergraph $G$ with $m$ edges satisfies $g_k(G)\le m/((k-1)^r+\sqrt{r}(k-1)^{r/2})+o(m)$.

\smallskip
Our next result extends Theorem~\ref{thm:pairs} to weighted hypergraphs with edges of arbitrary sizes.
Here $r$ is a lower bound on the size of every edge outside $E_1$.

\begin{theorem}\label{thm:general}
Let $k,r\ge2$ be integers and let $G$ be a hypergraph with nonnegative edge weights in which every edge has size $1$ or at least $r$.
Then
\begin{equation}\label{eq:general}
g_k(G)\le\frac{w_1+(k-1)\Delta_1}{k}
+\frac{r+1}{k+(r-1)\binom{k}{2}}
\sum_{j\ge r}\frac{w_j}{j+1}.
\end{equation}
If some edge of size at least $3$ has positive weight, then the inequality in \eqref{eq:general} is strict.
If all edge weights are zero, then equality holds.
Otherwise, equality holds if and only if one of the following conditions is satisfied.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt]
\item $r=2$, $|V|=k+1$ and $E_2=\binom{V}{2}$.
All edges of size $2$ have the same positive weight, and $w(v)$ is constant on $V$, possibly zero.
\item Every edge has size $1$, all edges have the same positive weight and $|E_1|\equiv1\pmod k$.
\end{enumerate}
\end{theorem}

When $r=2$ and all edges have size at most $2$, Theorem~\ref{thm:general} reduces to Theorem~\ref{thm:pairs}.
For $k=2$, it strengthens Theorem~\ref{thm:LZ} by characterizing all cases of equality.
For $k\ge3$, it also improves the coefficient of $w_j$ for every $j\ge2$.
Indeed, taking $r=2$, we see that the coefficient of $w_j$ in \eqref{eq:general} satisfies
\[
\frac{6}{k(k+1)(j+1)}
\le\frac{1}{(k-1)(j+1)}
<\frac{1}{j(k-1)+1},
\]
since $k(k+1)-6(k-1)=(k-2)(k-3)\ge0$ and $k>2$.
Moreover, for fixed $k\ge3$, the factor preceding the sum in \eqref{eq:general} is strictly decreasing in $r$, since its reciprocal is $\binom{k}{2}-k(k-2)/(r+1)$.

In particular, if $G$ is an unweighted $r$-uniform hypergraph with $r\ge3$ and $m>0$ edges, then Theorem~\ref{thm:general} implies that $g_k(G)<m/(k+(r-1)\binom{k}{2})$.
Since $g_k(G)$ is an integer, it follows that $g_k(G)\le\lceil m/(k+(r-1)\binom{k}{2})\rceil-1$.

We prove Theorem~\ref{thm:general} by induction on $k$.
The key step is to choose a class $X$ so that the induction hypothesis yields the bound in \eqref{eq:general} for each of the remaining $k-1$ classes.
In Lemma~\ref{lem:first}, we show that whenever the bound is attained or exceeded, we can choose $X$ with $\mu(X)$ strictly below this bound.
Thus, if equality holds for $G$, it must also hold for the hypergraph induced by $V\setminus X$.
We then use the structure of this induced hypergraph to determine the edges meeting $X$.

\section{Preliminaries}\label{sec:prelim}

Since deleting edges of weight zero and then isolated vertices affects neither $g_k(G)$ nor the bound in \eqref{eq:general}, we may assume that all edges have positive weight and that $G$ has no isolated vertices.
We write $f(S)=\sum_{v\in S}w(v)$ for the total weight of the edges of size $1$ contained in $S\subseteq V$.
When all edges have size $1$, we have $\mu(S)=f(S)$ and a simple greedy argument yields the following lemma.

\begin{lemma}\label{lem:single}
Suppose that $G$ has at least one edge and that every edge has size $1$.
Then
\[
g_k(G)\le \frac{w_1+(k-1)\Delta_1}{k}.
\]
Equality holds if and only if $m_1\equiv1\pmod k$ and all edges have the same weight.
\end{lemma}

\begin{proof}
We consider the vertices in nonincreasing order of their weights $w(v)$ and assign each vertex to a class whose current weight is smallest.
Let $X$ be a class of maximum weight in the resulting partition and let $v$ be the last vertex assigned to $X$.
Just before $v$ was assigned, $X$ had minimum weight, so each class had weight at least $f(X)-w(v)$.
Hence
\[
k\big(f(X)-w(v)\big)\le w_1-w(v),
\quad\text{so}\quad
g_k(G)\le f(X)\le\frac{w_1+(k-1)w(v)}{k}
\le\frac{w_1+(k-1)\Delta_1}{k}.
\]
If equality holds, then $w(v)=\Delta_1$ and all classes had the same weight just before $v$ was assigned.
At that time the total weight already assigned was $w_1-w(v)$.
Since all vertex weights are positive, $v$ was the last vertex in the ordering.
Thus all $m_1$ vertices have weight $\Delta_1$ and the first $m_1-1$ vertices were distributed equally among the $k$ classes.
In particular, $k$ divides $m_1-1$.
Conversely, if all weights are equal, then $g_k(G)=\lceil m_1/k\rceil\Delta_1$, which attains the bound when $m_1\equiv1\pmod k$.
\end{proof}

In what follows, we may suppose that $\mathcal E=E\setminus E_1$ is nonempty.
For $F\in\mathcal E$ and $S\subseteq V$, let
\[
p(F)=\frac{w(F)}{|F|+1}
\quad\text{and}\quad
P(S)=\sum_{\substack{F\in\mathcal E\\F\subseteq S}}p(F).
\]
With this choice, counting $p(F)$ once for $F$ and once for each vertex of $F$ yields exactly $w(F)$.

The proofs of the next two lemmas use the following observation.
For a given $\lambda\ge0$, we choose a partition $(U_1,\ldots,U_k)$ of $V$ minimizing
\[
\sum_{i=1}^k\left(P(U_i)+\frac{\lambda}{2}f(U_i)^2\right).
\]
For $u\in U_1$ and $1\le i\le k$, let
\[
p_i(u)=\sum_{\substack{F\in\mathcal E,\ u\in F\\F\setminus\{u\}\subseteq U_i}}p(F).
\]
Moving $u$ from $U_1$ to $U_i$ for some $i\ge2$ decreases $P(U_1)$ by $p_1(u)$ and increases $P(U_i)$ by $p_i(u)$.
The sum of the quadratic terms changes by $\lambda w(u)(f(U_i)-f(U_1)+w(u))$.
It follows from the minimality of the partition that
\begin{equation}\label{eq:move}
p_i(u)-p_1(u)\ge\lambda w(u)\big(f(U_1)-f(U_i)-w(u)\big).
\end{equation}
Moreover, equality holds if and only if the new partition also minimizes the sum.

For $k=2$, the bound in \eqref{eq:general} coincides with that of Lin and Zeng in Theorem~\ref{thm:LZ}.
Following their argument \cite{LZ}, we now determine when equality holds.

\begin{lemma}\label{lem:two}
Let $a=(w_1+\Delta_1)/2$ and suppose that $P(V)>0$.
If $g_2(G)=a+P(V)$, then $|V|=3$, $\mathcal E=\binom{V}{2}$, each edge of size $2$ has weight $P(V)$ and $w(v)$ is constant on $V$.
\end{lemma}

\begin{proof}
We take $\lambda=1/(2a)$ if $a>0$ and $\lambda=0$ otherwise.
Let $(X,Y)$ be any minimizing bipartition for this choice of $\lambda$.
By symmetry, we may assume that $\mu(X)\ge g_2(G)=a+P(V)$.
Take $U_1=X$ and $U_2=Y$ in \eqref{eq:move}.
Each edge $F\in\mathcal E$ contained in $X$ contributes $|F|p(F)=w(F)-p(F)$ to $\sum_{u\in X}p_1(u)$.
Thus
\[
\sum_{u\in X}p_1(u)=\mu(X)-f(X)-P(X)
\quad\text{and}\quad
\sum_{u\in X}p_2(u)\le P(V)-P(X),
\]
where the second sum counts precisely those edges of $\mathcal E$ meeting $X$ in one vertex, each with weight $p(F)$.
Summing \eqref{eq:move} over all $u\in X$ and using $f(Y)=w_1-f(X)$ and $w(u)\le\Delta_1$, we obtain
\begin{equation}\label{eq:identity}
\begin{aligned}
P(V)+f(X)-\mu(X)
&\ge\sum_{u\in X}\big(p_2(u)-p_1(u)\big)\\
&\ge\lambda\sum_{u\in X}w(u)\big(2f(X)-w_1-w(u)\big)\\
&\ge 2\lambda f(X)\big(f(X)-a\big)\ge f(X)-a.
\end{aligned}
\end{equation}
For $a>0$, the difference between the two sides of the last inequality is $(f(X)-a)^2/a$, while for $a=0$ we have $f(X)=0$.

Since $\mu(X)\ge a+P(V)$, we have $P(V)+f(X)-\mu(X)\le f(X)-a$, so equality holds throughout \eqref{eq:identity}.
In particular, $\mu(X)=a+P(V)$ and $f(X)=a$.
Equality in the first line implies that every edge of $\mathcal E$ not contained in $X$ meets $X$ in exactly one vertex.
Since the second line is obtained by summing \eqref{eq:move} over $u\in X$, equality must hold in \eqref{eq:move} for each $u\in X$.
Thus moving any vertex of $X$ to $Y$ results in another minimizing bipartition.

We claim that $X$ itself is the only edge of $\mathcal E$ contained in $X$.
To see this, fix $u\in X$.
If removing $u$ did not decrease $\mu(X)$, then $w(u)=p_1(u)=0$, and equality in \eqref{eq:move} would imply $p_2(u)=0$.
But every edge of $\mathcal E$ containing $u$ is counted by $p_1(u)$ or $p_2(u)$, so $u$ would be isolated, a contradiction.
Thus $\mu(X\setminus\{u\})<g_2(G)$ and hence $\mu(Y\cup\{u\})\ge g_2(G)$.

Applying \eqref{eq:identity} to the new minimizing bipartition with $Y\cup\{u\}$ in place of $X$, we see that every edge of $\mathcal E$ meets $Y\cup\{u\}$.
In particular, no edge of $\mathcal E$ is contained in $X\setminus\{u\}$.
Since $u$ was arbitrary, every edge of $\mathcal E$ contained in $X$ must contain all of $X$.
As $\mu(X)-f(X)=P(V)>0$, the claim follows and $w(X)=P(V)$.

The claim holds for any class $A$ with $\mu(A)\ge g_2(G)$ in a minimizing bipartition.
In particular, $Y\cup\{u\}$ is an edge of weight $P(V)$ for every $u\in X$.
Since $X\in\mathcal E$, we may choose distinct $u,v\in X$.
Since the edge $Y\cup\{v\}$ is not contained in the class $Y\cup\{u\}$, it meets this class in exactly one vertex.
Their intersection is $Y$, so $|Y|=1$.
Applying the same argument with $Y\cup\{u\}$ in place of $X$ yields $|X\setminus\{u\}|=1$.
Thus $|V|=3$ and all three pairs are edges of weight $P(V)$.
An edge of size $3$ would meet $X$ in two vertices, which is impossible.
Finally, since the sum of the vertex weights on each of the three pairs is $a$, all three vertex weights are equal.
\end{proof}

For the remainder of this section, we fix integers $k\ge3$ and $r\ge2$ such that $|F|\ge r$ for every $F\in\mathcal E$.
For $S\subseteq V$, let $G[S]$ denote the hypergraph induced by $S$, with each edge retaining its original weight.
Write $\Delta_1(S)=\max_{v\in S}w(v)$, where $\Delta_1(\emptyset)=0$.
For $i\ge2$, let
\[
c_i=\frac{i+(r-1)\binom{i}{2}}{r+1}
\quad\text{and}\quad
T_i(S)=\frac{f(S)+(i-1)\Delta_1(S)}{i}+\frac{P(S)}{c_i}.
\]
Thus $T_i(S)$ is the bound in \eqref{eq:general} for a partition of $G[S]$ into $i$ classes.
For convenience, we write
\[
h=\frac{w_1-\Delta_1}{k},\qquad t=\frac{P(V)}{c_k}
\quad\text{and}\quad T=T_k(V)=\Delta_1+h+t.
\]
To apply the induction hypothesis to $G[V\setminus X]$, we seek a first class $X$ for which $T_{k-1}(V\setminus X)\le T$.
The next lemma shows that, under the assumption $g_k(G)\ge T$, such a class can be chosen with $\mu(X)<T$.

\begin{lemma}\label{lem:first}
If $g_k(G)\ge T$, then there is a partition $(X,Y)$ of $V$ such that
\begin{equation}\label{eq:first}
\mu(X)<T\quad\text{and}\quad T_{k-1}(Y)\le T.
\end{equation}
Moreover, if $T_{k-1}(Y)=T$ for this partition, then
\[
f(X)=h,\quad \Delta_1(Y)=\Delta_1
\quad\text{and}\quad P(Y)=c_{k-1}t.
\]
In this case, no edge of $\mathcal E$ is contained in $X$ and, if $r=2$, every edge of $\mathcal E$ meets $X$ in at most one vertex.
\end{lemma}

\begin{proof}
Let
\[
B=\frac{c_{k-1}}{k-1}
\quad\text{and}\quad
L=c_k-c_{k-1}=\frac{1+(k-1)(r-1)}{r+1}.
\]
For $X\subseteq V$ and $Y=V\setminus X$, the sum of $p(F)$ over all edges $F\in\mathcal E$ meeting $X$ is $P(V)-P(Y)$.
Using $f(Y)=kh+\Delta_1-f(X)$ and $P(V)=c_kt$ in the definition of $T_{k-1}(Y)$, we obtain
\begin{equation}\label{eq:induction}
\begin{aligned}
c_{k-1}\big(T-T_{k-1}(Y)\big)=B\big(f(X)-h\big)+P(V)-P(Y)-Lt +(k-2)B\big(\Delta_1-\Delta_1(Y)\big).
\end{aligned}
\end{equation}
Since $\Delta_1(Y)\le\Delta_1$, \eqref{eq:first} will follow once we find a set $X$ with $\mu(X)<T$ and
\[
B\big(f(X)-h\big)+P(V)-P(Y)\ge Lt.
\]

To this end, we choose a minimizing partition $(U_1,\ldots,U_k)$ as above, with
\[
\lambda=\frac{L-B}{kh}\quad\text{if }h>0
\qquad\text{and}\qquad \lambda=0\quad\text{if }h=0.
\]
Note that $L-B=k(r-1)/(2(r+1))>0$.
Since $g_k(G)\ge T$, we may assume after relabeling the classes that $\mu(U_1)\ge T$.
We remove vertices from $U_1$ one at a time in nonincreasing order of $w(u)$, stopping as soon as the remaining set $X$ satisfies $\mu(X)<T$.
Let $v$ be the last vertex removed and write $Z=X\cup\{v\}$.
Our choice of $v$ ensures that $\mu(Z)\ge T$ and $w(u)\le w(v)$ for every $u\in X$.

We next estimate $P(V)-P(Y)$ using the original partition.
For each $u\in X$, summing \eqref{eq:move} over $i=2,\ldots,k$ yields
\begin{align*}
\sum_{i=2}^k p_i(u)
&\ge (k-1)p_1(u)+\lambda w(u)\big(kf(U_1)-w_1-(k-1)w(u)\big)\\
&\ge (k-1)p_1(u)+\lambda w(u)\big(k(f(X)-h)-(\Delta_1-w(v))\big),
\end{align*}
where the second inequality follows from $f(U_1)\ge f(X)+w(v)$, $w_1=kh+\Delta_1$ and $w(u)\le w(v)$.

Every edge of $\mathcal E$ contained in $Z$ meets $X$, since it has at least two vertices and $Z=X\cup\{v\}$.
An edge counted by $p_i(u)$ for $u\in X$ and $i\ge2$ meets $U_1$ only in $u$ and has all its other vertices in $U_i$.
Hence it is not contained in $Z$ and determines both $u$ and $i$ uniquely.
On the other hand, each edge $F\in\mathcal E$ contained in $Z$ contributes $|F\cap X|p(F)$ to $\sum_{u\in X}p_1(u)$.
Combining these observations with the preceding inequality, we obtain
\begin{equation}\label{eq:count}
\begin{aligned}
P(V)-P(Y)&\ge P(Z)+\sum_{u\in X}\sum_{i=2}^k p_i(u)\\
&\ge\sum_{\substack{F\in\mathcal E\\ F\subseteq Z}}\big(1+(k-1)|F\cap X|\big)p(F)
+\lambda f(X)\big(k(f(X)-h)-(\Delta_1-w(v))\big).
\end{aligned}
\end{equation}
For each edge $F\in\mathcal E$ of size $j$ contained in $Z$, we have $|F\cap X|\ge j-1$ and
\[
\frac{1+(k-1)(j-1)}{j+1}
=k-1-\frac{2k-3}{j+1}
\ge k-1-\frac{2k-3}{r+1}=L.
\]
Thus the contribution of $F$ to the last sum in \eqref{eq:count} is at least $Lw(F)$, with equality if and only if $j=r$ and $v\in F$.
Since the edges counted by $P(Z)$ have total weight $\mu(Z)-f(Z)$, we have
\[
P(V)-P(Y)\ge L\big(\mu(Z)-f(Z)\big)+\lambda f(X)\big(k(f(X)-h)-(\Delta_1-w(v))\big).
\]

The choice of $\lambda$ ensures that
\[
\big(k\lambda f(X)-(L-B)\big)\big(f(X)-h\big)=k\lambda\big(f(X)-h\big)^2.
\]
Indeed, if $h>0$, then $k\lambda h=L-B$.
If $h=0$, at most one vertex has positive weight $w(u)$, and any such vertex in $U_1$ was removed first.
Hence $f(X)=0$ in this case.
Combining the last two displays and using $f(Z)=f(X)+w(v)$ and $T=\Delta_1+h+t$, we obtain
\begin{equation}\label{eq:square}
\begin{aligned}
B\big(f(X)-h\big)+P(V)-P(Y)-Lt
&\ge L\big(\mu(Z)-T\big)+k\lambda\big(f(X)-h\big)^2\\
&\quad +\big(L-\lambda f(X)\big)\big(\Delta_1-w(v)\big).
\end{aligned}
\end{equation}
The first two terms on the right are nonnegative since $\mu(Z)\ge T$ and $\lambda\ge0$.
The last term vanishes if $w(v)=\Delta_1$.
If $w(v)<\Delta_1$, then $X$ contains no vertex of weight $\Delta_1$, so $f(X)\le w_1-\Delta_1=kh$.
In this case, $L-\lambda f(X)\ge B>0$ by the choice of $\lambda$.
Thus \eqref{eq:first} follows from \eqref{eq:induction} and \eqref{eq:square}.

We now suppose that $T_{k-1}(Y)=T$.
By \eqref{eq:induction} and \eqref{eq:square}, we have $\Delta_1(Y)=\Delta_1$ and equality throughout the estimates for $P(V)-P(Y)$.
In particular, $k\lambda(f(X)-h)^2=0$.
If $h>0$, then $\lambda>0$ and hence $f(X)=h$.
For $h=0$, we have already seen that $f(X)=0$.
In either case, $P(V)-P(Y)=Lt$ and hence $P(Y)=(c_k-L)t=c_{k-1}t$.

Equality in the estimate for the contribution of each edge counted by $P(Z)$ implies that every such edge has size $r$ and contains $v$.
Thus no edge of $\mathcal E$ is contained in $X$.
Equality in the first line of \eqref{eq:count} implies that every other edge of $\mathcal E$ meeting $X$ is counted by some $p_i(u)$ with $u\in X$ and $i\ge2$.
Thus each such edge meets $X$ in exactly one vertex.
When $r=2$, the same holds for the edges counted by $P(Z)$.
\end{proof}

\section{Proof of Theorems \ref{thm:pairs} and \ref{thm:general}}\label{sec:proof}

It suffices to prove Theorem~\ref{thm:general}.
Indeed, if $r=2$ and all edges have size at most $2$, then $P(V)=w_2/3$ and $c_k=\binom{k+1}{2}/3$, so both the bound and the cases of equality reduce to those in Theorem~\ref{thm:pairs}.

If all edge weights are zero, then equality clearly holds.
If all remaining edges have size $1$, then the result follows from Lemma~\ref{lem:single}.
We may therefore suppose that $\mathcal E\ne\emptyset$.

We first verify that equality holds in case \textup{(i)} of Theorem~\ref{thm:general}.
Let $t$ be the common weight of the pairs.
Then the bound in \eqref{eq:general} is $2\Delta_1+t$.
Every partition into $k$ classes has a class containing at least two vertices, so $g_k(G)\ge2\Delta_1+t$.
Equality is attained by taking one class of size $2$ and all other classes of size $1$.

It remains to prove the upper bound and to show that equality is possible only in case \textup{(i)}.
We proceed by induction on $k$.
For $k=2$, these two assertions follow from Theorem~\ref{thm:LZ} and Lemma~\ref{lem:two}, respectively.
Suppose now that $k\ge3$ and that the assertion holds for $k-1$.
With the notation of Section~\ref{sec:prelim}, we need only consider the case $g_k(G)\ge T$.
Choose a partition $(X,Y)$ as in Lemma~\ref{lem:first}.
Adjoining $X$ to an optimal partition of $G[Y]$ into $k-1$ classes and applying the induction hypothesis, we obtain
\[
T\le g_k(G)\le\max\{\mu(X),g_{k-1}(G[Y])\}
\le\max\{\mu(X),T_{k-1}(Y)\}\le T.
\]
This proves \eqref{eq:general}.
Moreover, since $\mu(X)<T$, we must have
\[
g_{k-1}(G[Y])=T_{k-1}(Y)=T.
\]
It now follows from Lemma~\ref{lem:first} that
\begin{equation}\label{eq:remaining}
f(X)=h,\qquad f(Y)=(k-1)h+\Delta_1,\qquad
\Delta_1(Y)=\Delta_1\quad\text{and}\quad P(Y)=c_{k-1}t>0.
\end{equation}

Since $P(Y)>0$, the induction hypothesis implies that $G[Y]$ satisfies \textup{(i)} with $k-1$ in place of $k$, apart from isolated vertices.
Thus $r=2$ and the nonisolated vertices of $G[Y]$ form a set $S$ of size $k$.
The edges of $G[Y]$ of size at least $2$ are precisely the pairs in $S$.
Each vertex of $S$ has weight $\Delta_1(Y)=\Delta_1$, and the common weight of the pairs is
\[
\frac{3P(Y)}{\binom{k}{2}}=\frac{3c_{k-1}t}{\binom{k}{2}}=t.
\]
Comparing $f(Y)=k\Delta_1$ with \eqref{eq:remaining}, we obtain $h=\Delta_1$.
Consequently, $f(X)=\Delta_1$ and $T=2\Delta_1+t$.

We next determine the edges of $\mathcal E$ meeting $X$.
Fix $y\in S$ and consider the partition in which $X\cup\{y\}$ is one class and the remaining $k-1$ vertices of $S$ lie in separate classes.
The vertices of $Y\setminus S$ are isolated in $G[Y]$ and may be assigned arbitrarily to the latter $k-1$ classes.
Each of these classes has weight $\Delta_1<T$.
As $g_k(G)=T$, it follows that $\mu(X\cup\{y\})\ge T$.
By Lemma~\ref{lem:first}, every edge of $\mathcal E$ meets $X$ in at most one vertex.
Hence the only edges of $\mathcal E$ contained in $X\cup\{y\}$ are pairs joining $y$ to $X$.
Since $f(X)=w(y)=\Delta_1$, we have
\[
\sum_{x\in X}w(\{x,y\})=\mu(X\cup\{y\})-2\Delta_1\ge t.
\]
Each such pair contributes one third of its weight to $P(V)-P(Y)$.
Summing over all $y\in S$ and using \eqref{eq:remaining}, we obtain
\[
kt\le\sum_{y\in S}\sum_{x\in X}w(\{x,y\})
\le 3\big(P(V)-P(Y)\big)=3(c_k-c_{k-1})t=kt.
\]
It follows that equality holds throughout.
In particular, for every $y\in S$, the pairs joining $y$ to $X$ have total weight $t$ and $\mu(X\cup\{y\})=T$.
Moreover, these pairs account for the entire difference $P(V)-P(Y)$, so no other edge of $\mathcal E$ meets $X$.
Thus every vertex of $Y\setminus S$ is isolated in $G$, and hence $Y=S$.

It remains to show that all these pairs have a common vertex in $X$.
Since $t>0$, we may choose $x\in X$ and $y\in S$ with $w(\{x,y\})>0$.
For any $z\in S\setminus\{y\}$, we move $x$ from $X\cup\{y\}$ to the class $\{z\}$ in the partition considered above.
The first class loses the edge $\{x,y\}$, so its weight drops below $T$.
Since $g_k(G)=T$, the new class $\{x,z\}$ must have weight at least $T$.
Hence
\[
2\Delta_1+t=T\le w(x)+\Delta_1+w(\{x,z\})\le 2\Delta_1+t.
\]
Here the last inequality holds since $w(x)\le\Delta_1$ and the pairs joining $z$ to $X$ have total weight $t$.
It follows that $w(x)=\Delta_1$ and $w(\{x,z\})=t$ for every $z\in S\setminus\{y\}$.
Interchanging the roles of $y$ and any such $z$ yields $w(\{x,y\})=t$ as well.
Since the pairs joining each vertex of $S$ to $X$ have total weight $t$, they must all contain $x$.
Together with $w(x)=f(X)$, this implies that every vertex of $X\setminus\{x\}$ is isolated in $G$.
Therefore $V=S\cup\{x\}$ and $G$ satisfies \textup{(i)}.
In particular, equality is impossible if some edge of size at least $3$ has positive weight.
This completes the proof.\hfill$\square$

\section*{Declaration on the Use of AI}
The authors used ChatGPT (GPT-6.3) to assist in discussing proof strategies, checking proofs, and improving exposition.

\end{document}